\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Which coordinate may be a quadratic integer?},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Which coordinate may be a quadratic integer?}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct ternary quartics for which moving the sole
permitted quadratic integer from the first coordinate to
the second can change the decision problem from decidable
to undecidable or conversely.
Over a suitable decidable totally real multiquadratic field,
the two parameter sets can have any prescribed pair of
computably enumerable truth-table degrees.
We use quadratic residue conditions on a tree to place a
square root in a chosen coordinate of a Pell equation.
Descent on a fixed elliptic curve leaves only two possible
levels, both subject to the same obstruction.
The ternary and quaternary quartics are smooth and
geometrically integral and have smooth integral points
at every prime.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.

\tableofcontents
\section{Introduction}

The identity \(92^2-23(\sqrt{367})^2=23\) uses just one
nonrational number. If \(Y\) has to be an integer,
\(X^2=23(Y^2+1)\) has odd order at \(23\). Consequently
the first coordinate cannot do the same job over a field
unramified at \(23\). We use this difference to prescribe
two decision problems on the very same equations.

Fix an effective algebraic closure of \(\Q\). A subfield
is decidable here if membership in it is decidable.
Effective Northcott means that for each rational \(B\ge1\)
one can list all its elements of absolute multiplicative
Weil height at most \(B\). We write \(\mathcal O_L\)
for the algebraic integers in \(L\). A truth-table reduction
computes a finite list of queries and a Boolean function of
the answers before seeing them. Mutual reducibility defines
equality of degrees. The construction uses only finite
conjunctions in one direction and single queries in the other.

\begin{definition}
For \(a\ge1,\ j=0,1\), set
\begin{equation}\label{eq:quart106}
 H=X^2+j a^2W^2-aY^2+Z-a,\qquad
 F_{a,j}=H(H-a^3)-Z^3 .
\end{equation}
Omit \(W\) when \(j=0\). Put
\(\mathcal D_L=\{\xi\in L:\xi^2\in\Z\}\).
In the \(X\) test for \(F_{a,j}=0\), take \(X\in\mathcal D_L\)
and all other coordinates in \(\Z\). Interchange \(X\) and
\(Y\) in the domain for the \(Y\) test. The \(X\)-or-\(Y\)
test accepts their union. Define
\(S(a)=\{q\text{ prime}:q\equiv3\bmod4,\ v_q(a)\text{ odd}\}\).
\end{definition}

Every element of \(\mathcal D_L\) is an algebraic integer
of degree at most two. A smooth integral point at a prime
\(p\) means a point over \(\Z_p\) with at least one
partial derivative a unit. Given computably enumerable sets
\(I\subseteq J\) of nonnegative integers we shall construct
an increasing computable sequence of primes
\(\lambda_i\equiv7\bmod24\) and a decidable set \(T\)
of primes seven modulo twelve disjoint from that sequence.
Put
\[
 M=T\cup\{\lambda_i:i\in I\},\qquad
 G=\{q\text{ prime}:q\equiv3\bmod4,\ q\ne3\}
                         \setminus\{\lambda_i:i\notin J\}.
\]

\begin{restated}{th:positions106}
For any such \(I,J\) there are data as above and a decidable
totally real multiquadratic field \(L\) of infinite degree
with effective Northcott, with the following properties
for every \(a\ge1\) in both arities.
The \(X\) test succeeds precisely for \(S(a)\subseteq M\),
even if \(X,Z\in L,\ Y\in\Q,\ W\in\Z\).
The \(X\)-or-\(Y\) test succeeds precisely for
\(S(a)\subseteq G\), equivalently for solubility over any
ring \(\mathcal O_L\subseteq B\subseteq L\).
When \(v_2(a)\) is odd the \(Y\) test alone gives this
second criterion. The prescribed witnesses can always be
taken with \(Z=W=0,\ X^2-aY^2=a\), so the criteria hold
for the binary equation too. All the quartics are smooth
and geometrically integral, have real points and smooth
integral points at every prime, and have no affine line
factor over \(\mathbb C\).
\end{restated}

\paragraph{Corollaries~\ref{cor:degrees106} and~\ref{cor:swap106}.}
The first two parameter sets have the respective truth-table
degrees of \(I,J\). Any pair of computably enumerable degrees
is possible. The two individual tests realise this pair on
\(a=4n+2,\ n\ge0\), since \(S(2\lambda_i)=\{\lambda_i\}\).
Choosing \(I=J\) to be the halting set gives one many-one
reduction for all the indicated rings, with many-one complete
parameter sets. We prescribe the complexity of these particular
families. The field may change with the pair of enumerations.

\paragraph{The two choices.}
Figure~\ref{fig:choice106} shows how each Pell equation
produces the same level. For instance with \(a=14\),
\(k=1,\ b=2,\ c=7,\ P=949\), the first identity
\(2309^2-1898\cdot53^2=-1\) gives
\(106^2\cdot6643-14\cdot2309^2=14\).
The prime factors of the square root in \(X\) include
seven. In the second construction the corresponding primes
of \(A\) are kept out of the radical.

\begin{figure}[htbp]
\centering
\begin{tikzcd}[row sep=2em,column sep=5em]
 u^2-bPv^2=-1 \arrow[d,"a=k^2bc"'] & &
 A s^2-Rt^2=1 \arrow[d,"a=k^2A"]\\
 (kbv\sqrt{cP},u)\arrow[r] & X^2-aY^2=a &
 (kAs,t\sqrt R)\arrow[l]
\end{tikzcd}
\caption{The two pairs \((X,Y)\) solve the same equation.
The first uses a square root in \(X\), the second in \(Y\).}
\label{fig:choice106}
\end{figure}
\paragraph{Precedents.}
Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} proved the representation theorem
underlying the negative solution to Hilbert's tenth
problem over the integers with unrestricted arity.
The preprint of Sun and Xie~\cite{SX} gives bounds
of four nonnegative or five unrestricted integer variables.
Here we allow algebraic integers in an infinite extension
and impose local and geometric restrictions on the equations.
Poonen~\cite{Poonen03} used an elliptic curve and a
choice of inverted primes to obtain undecidability in
a large subring of \(\Q\). Mazur and Rubin~\cite{MR104}
studied changes of Selmer rank under quadratic twists
and applications to Hilbert's tenth problem.
The local mechanism in their Lemma~2.10 explains the
choice of primes at which the two-torsion cubic has no
root. We give the descent needed here directly.
The finite-height property of multiquadratic fields falls
under Bombieri and Zannier~\cite{BZ103}. We need an
effective cutoff on the layers, which we prove below.

Ganz~\cite[Theorem~5.2(3) and Proposition~5.13(2)]{Ganz103}
studies degrees of Diophantine problems over algebraic fields
and gives a binary norm construction involving a transcendental
element. We keep the extension algebraic and its membership
decidable. Our prime choices use classical Pell descent
\cite{Lem106} to put the square root in one specified
coordinate. One construction puts the prime factors three
modulo four into that square root. The other places them
in the complementary factor of a Pell solution.
The elliptic curve ensures that the extra coordinates
cannot invalidate these restrictions, although locally
they remove every obstruction to smooth solubility.

The reductions act on program indices by a computable map
to prime labels. We do not represent arbitrary enumerable
sets by substituting the program index directly into
the parameter. With all coordinates in the ordinary integers,
this particular family is decidable, as explained in
Remark~\ref{rem:ordinary106}.
\section{The field and the elliptic curve}
The time at which an index enters a computably enumerable
set need not be bounded by a computable function of that
index. If a late entry forced the field to contain a
particular small square root, the proposed membership
algorithm could fail. The following bound allows us to decide
membership without knowing these entry times.

Write
\(K_{-1}=\Q\). At each stage \(n\ge0\) adjoin to \(K_{n-1}\)
the square roots of a finite list of positive integers
\(d_{n,1},\ldots,d_{n,k_n}\), obtaining \(K_n\). Empty lists
are allowed. Put \(L=\bigcup_n K_n\).

\begin{lemma}\label{lem:inertia103c}
Suppose the lists are computable by stage. At each nonempty stage
\(n\) suppose there is a finite set \(P_n\) of odd primes
\(p>2^n\) unramified in \(K_{n-1}\), such that
\[
 \big(v_p(d_{n,j})\bmod2\big)_{p\in P_n,\ 1\le j\le k_n}
              \quad\text{has rank }k_n\text{ over }\mathbb F_2 .
\]
Then \(L\) is a decidable subfield with effective Northcott,
and \(\mathcal O_L\) is decidable. For any
\(\alpha\in K_n\setminus K_{n-1}\) there is a \(p\in P_n\)
such that
\begin{equation}\label{eq:inertia103c}
                     p\le4\exp(4h(\alpha)),
\end{equation}
where \(h\) is the absolute logarithmic Weil height.
\end{lemma}

\begin{proof}
At an odd rational prime, adjoining square roots of units gives
at most an unramified extension of degree two. After that extension
it suffices to adjoin a square root of the uniformiser to obtain
all the remaining square roots. Thus at any prime in \(P_n\)
with a nonzero row, inertia in \(K_n/\Q\) has order two.
Its nonidentity element changes exactly the signs in that row.
It fixes \(K_{n-1}\). Since the rows span the whole sign space,
these elements generate \(\operatorname{Gal}(K_n/K_{n-1})\),
which has order \(2^{k_n}\). In particular some such element
\(\sigma\) moves \(\alpha\). The group over \(\Q\) is abelian,
so the same element belongs to inertia at every place over the
chosen \(p\).

Normalise the absolute values at \(v\mid p\) by \(|p|_v=p^{-1}\)
and use the usual local degree weights divided by \([K_n:\Q]\).
Since the ramification index is two,
\[
 |\alpha-\sigma\alpha|_v
 \le p^{-1/2}\max(1,|\alpha|_v)\max(1,|\sigma\alpha|_v).
\]
For a local integer this follows by reduction modulo the maximal
ideal. Otherwise apply that reduction to \(1/\alpha\) and use
\(|\sigma\alpha|_v=|\alpha|_v\).
At other finite places omit the factor \(p^{-1/2}\), and at
infinite places use 2 in its place. The product formula for the
nonzero difference gives
\[
              0\le\log2+2h(\alpha)-\tfrac12\log p .
\]
This proves \eqref{eq:inertia103c} even for nonintegral elements.

Given \(B\ge1\), choose \(n_0\) with \(2^{n_0}>4B^4\).
Every element of \(L\) of multiplicative height at most \(B\)
belongs to \(K_{n_0}\). This finite layer is computable.
For degrees \(d\le[K_{n_0}:\Q]\), the primitive integral
minimal polynomial of such an element has all coefficients
bounded by \(2^dB^d\), by expanding the product over its roots
and using the formula for the multiplicative height. Enumerate
these polynomials and test field membership and height at their
roots. The comparisons are effective since the multiplicative
height of an algebraic number is real algebraic. This gives
effective Northcott. For an arbitrary algebraic number take
a rational upper bound on its height in this algorithm.
Integrality is decided by its minimal polynomial.
\end{proof}

Call an odd prime \(p\) admissible here if \(p\equiv1\bmod3\)
and \(2\) is not a cube modulo \(p\). We will need all
four possible residues of \(p\) modulo eight.

\begin{lemma}\label{lem:curve106}
Let \(M\) be any compositum of real quadratic fields
whose radicands are positive and supported on admissible primes.
Then the only affine \(M\)-points of
\[
                      \mathcal E:\quad y^2+y=x^3
\]
are \((0,0)\) and \((0,-1)\).
\end{lemma}

\begin{proof}
Write \(\alpha=\sqrt[3]{2}\) and \(K=\Q(\alpha)\).
For every positive squarefree \(d\) supported on admissible primes, including \(d=1\), we first show that
\[
                      E_d:\quad V^2=U^3+16d^3
\]
has rank zero over \(\Q\). These are the quadratic
twists of \(E_1\), which is obtained from \(\mathcal E\)
by \(U=4x,\ V=4(2y+1)\).

For a rational affine point of \(E_d\) the element
\(b=U+2d\alpha\) has norm \(V^2\ne0\). We claim that
all its finite orders are even. There is just one prime
over two and one over three, by the Eisenstein polynomials
of \(\alpha\) and \(\alpha+1\) respectively. Both have
residue degree one. Each prime dividing \(d\) is inert,
since \(X^3-2\) remains irreducible there, and has
residue degree three. In all these cases use the norm.
At any other prime \(p\), a pole of \(U\) has even order
by the curve equation, and \(p\) is unramified.
If \(U\) is integral at \(p\), any prime over \(p\)
dividing \(b\) has \(\alpha=-U/(2d)\) in the residue
field. There is at most one such prime, of residue degree
one, because the discriminant of \(X^3-2\) is \(-108\).
The norm again suffices.

The Minkowski bound for \(K\) is at most
\((4/\pi)(6/27)\sqrt{108}<3\), and the unique ideal
of norm two is \((\alpha)\). Thus \(K\) has class number
one and \(b\) is a square times a unit of positive norm.
The unit rank is one. Modulo squares the positive-norm
units have at most two classes, since \(-1\) has negative
norm. The unit \(\alpha-1\) represents the nontrivial
class. Indeed its norm is one and at the prime above two
every unit square is one modulo \(\alpha^2\), whereas
\(\alpha-1\) is not.

To determine the local class at two, the oddness of \(d\)
suffices. If \(v_2(U)\le0\), the equation for \(V\)
gives \(v_2(U)=-2m\) with \(m\ge0\). Then
\(2^{2m}b\equiv1\bmod\alpha^2\). Order one for \(U\)
would give order three for \(V^2\). In all remaining
cases, including \(U=0\), we have
\[
               b/\alpha^4=d+U/\alpha^4\equiv1\bmod\alpha^2 .
\]
The removed factors are squares. This excludes the other
unit class, so \(b\) is a square in \(K\).

For completeness, let \(r_i\) be the three conjugates
of a square root of \(b\), choosing its sign so that
\(\prod_i r_i=-V\). Put
\(s=\sum r_i,\ w=\sum_{i<j}r_ir_j\), both rational.
Expansion gives
\[
           (U+z)^3+16d^3-(-V-sz)^2=z(z-w)^2 .
\]
The chord and tangent law therefore gives a rational half
of \((U,V)\) at \((U+w,-V-sw)\), including the case
\(w=0\). Every rational point is divisible by two.
Finite generation~\cite[Chapter VIII]{AEC} proves the
rank assertion.

At any finite multiquadratic layer, the rationalised
Mordell--Weil group of \(E_1\) decomposes into character
spaces for the elementary abelian Galois group. The
space for \(d\) comes from \(E_d(\Q)\) by the change
\((U,V)\mapsto(U/d,V/(d\sqrt d))\). Indeed the character
projection is a rational multiple of the signed sum of
conjugate points, and the sum transforms by that character.
All spaces thus vanish. There is no point of order two,
since the required cubic root has degree three.
The residue field at two is contained in \(\mathbb F_4\),
since the Galois group has exponent at most two and
the residue field extension is cyclic. Good reduction at
two injects the odd torsion into \(\mathcal E(\mathbb F_4)\).
On that group the tangent slope is \(x^2\), so the
abscissa of the double is \(x^4=x\). A finite point
cannot equal its own double, so every such point has
order three. In characteristic zero the flex condition
at a finite point of odd order gives
\(3x(x^3+1)=0\) for three-torsion, by the doubling formula.
The only real possibility is \(x=0\). This proves the
assertion over every finite layer.
\end{proof}

\begin{lemma}\label{lem:shape106}
Every hypersurface in \eqref{eq:quart106} is smooth and
geometrically integral. It has real points and smooth
integral points at all primes, and over \(\mathbb C\) it
has no affine line factor. Over a field as in
Lemma~\ref{lem:curve106}, every point satisfies
\begin{equation}\label{eq:levels106}
      Z=0,\qquad X^2+j a^2W^2=a(Y^2+u),
                    \qquad u\in\{1,1+a^2\}.
\end{equation}
Conversely these conditions suffice.
\end{lemma}
\begin{proof}
Project to \((x,y)=(Z/a^2,-H/a^3)\) on \(\mathcal E\).
The two affine points give precisely \eqref{eq:levels106}.
Over the reals take \(X=\sqrt a\) with all other coordinates
zero. At primes dividing \(a\), set \(Z=1\) and all other
coordinates zero modulo the prime. Then \(H=1\) and
\(F_Z=-1\) there. At an odd prime not dividing \(a\), set
\(W=Z=0\) and represent \(a\) by \(X^2-aY^2\)
modulo the prime using either the split form or the
surjective norm of the quadratic finite field extension.
Here \(F_Z=-a^3\). At two for odd \(a\) use the origin,
where \(H\equiv a^3\) and \(F_Z\) is odd. Hensel's
lemma gives the required points.

Over \(\mathbb C\) write \(X^2-aY^2=UV\). The equation
over the affine elliptic curve takes the form
\[
 UV=f-j a^2W^2,\qquad f=a-a^2x-a^3y.
\]
The quotient embeds in the Laurent polynomial ring in \(U\)
over the affine curve ring with \(W\) adjoined when present.
Indeed the relation reduces mixed monomials to nonnegative
powers of \(U\) and strictly positive powers of \(V\).
They have distinct Laurent exponents and nonzero coefficients
over a domain. The zero scheme of \(f\) has coordinate
algebra given by the cubic
\[
                 (Z-a)(Z-a-a^3)-Z^3.
\]
A rational root would give a rational point on the elliptic
curve and thus \(Z=0\), which is impossible. The cubic is
separable by irreducibility. Hence the three zeros are simple.
This proves smoothness even where \(U=V=0\) and \(W=0\)
when present.

In arity three every morphism from an affine line has constant
projection to the elliptic curve, by extension to the projective
line and Riemann--Hurwitz. Over \(f\ne0\) the fibre is a
multiplicative group, admitting only constant maps from an
affine line. This rules out a product with the affine line.
In arity four the smooth divisor \(U=0\) is a line times
the cover \(a^2W^2=f\). The completion of this cover has
genus three by Riemann--Hurwitz, since it branches at the
three simple zeros and the pole of order three at infinity.
Thus the divisor has first Betti number at least six. Its
complement is the affine elliptic curve times
\(\mathbb C^\times\times\mathbb C\), of second Betti number
two. In the Gysin sequence the map from this second
cohomology to the first cohomology of the divisor cannot
be surjective. The threefold has nonzero third cohomology
over \(\Q\), excluding a product with a line by the dimension
bound for smooth affine surfaces~\cite[Theorem~7.2]{Milnor103}.
\end{proof}

\section{Prescribing the two parameter sets}
We first record the freedom to choose auxiliary primes.
Given a reduced residue class modulo a multiple of \(24\)
which is one modulo three, there are infinitely many
admissible primes in this class. Indeed the splitting field
of \(T^3-2\) has group \(S_3\) and maximal abelian subfield
\(\Q(\sqrt{-3})\). This subfield is exactly the intersection
with the cyclotomic field of the modulus. A three-cycle and
the specified cyclotomic automorphism agree on it. Apply
Chebotarev~\cite{Cheb51} in the compositum. An irreducible
cubic modulo the resulting prime has no root. All the prime
searches below can thus be made by enumeration.

We use the classical factorisation of a least Pell solution
into two consecutive integers. For the history of such
descents see Lemmermeyer~\cite{Lem106}. We give the details
because we need to prescribe which factor receives each
prime, while also requiring that every auxiliary prime be
admissible.

Let \(D>1\) be squarefree and \(D\equiv1,2\bmod4\).
Take the least \(h>1\) with \(h^2-Dl^2=1\), \(l>0\),
which exists by Pell's theorem. Then \(l\) is even by
reduction modulo four, and \(h\) is odd. The consecutive
integers \((h-1)/2,(h+1)/2\) have product \(D(l/2)^2\).
Consequently
\begin{equation}\label{eq:cut106}
         C_0 s^2-C_1 t^2=1,\qquad C_0 C_1=D,
             \quad C_0>1,\qquad s,t\in\Z_{>0}.
\end{equation}
Indeed \(C_0=1\) would give the smaller solution \(s<h\).
Give the primes of \(C_i\) colour \(i\). For each odd prime
\(q\mid D\), the product of the primes of the opposite
colour has Legendre symbol
\begin{equation}\label{eq:rule106}
       \begin{cases}
       \left(\frac{-1}q\right)&\text{if }q\text{ has colour }0,\\
       1&\text{if }q\text{ has colour }1
       \end{cases}
\end{equation}
at \(q\), by reduction of \eqref{eq:cut106}. There is no
row at two.

\begin{lemma}\label{lem:x106}
Let \(b\ge1\) be squarefree with \(S(b)=\varnothing\).
There is a product \(P\) of distinct admissible primes
one modulo four, coprime to \(b\), such that
\[
                       u^2-bP v^2=-1
\]
has an integral solution. The primes can exceed any given
bound, and the symbols of \(P\) at finitely many primes
\(q\equiv3\bmod4,\ q\ne3\), may be prescribed arbitrarily
in \(\{1,-1\}\).
\end{lemma}
\begin{proof}
Take one new prime \(p_0\) and one \(p_l\) for each prime
\(l\mid b\). In the graph on the primes of \(bP\),
\(P=p_0\prod_{l\mid b}p_l\), join two vertices when their
quadratic residue symbol is negative. This is symmetric by
reciprocity. At two use the symbol of two at the odd vertex.
Retain all existing edges among the primes of \(b\).
The only new edges are
\[
                         l\ \text{---}\ p_l\ \text{---}\ p_0
                                      \qquad(l\mid b).
\]
Choose the primes successively by the prime search above
and the Chinese remainder theorem. The edge to two, if
required, uses residue five modulo eight. Otherwise use one.
Additional requested symbols can all be imposed on \(p_0\)
and made positive for every \(p_l\).

Apply \eqref{eq:cut106} to \(D=bP\). At every odd vertex
the number of edges going to the other colour is even by
\eqref{eq:rule106}. The sum of these numbers over all
vertices counts such edges twice, so this holds at two as
well. The condition at \(p_l\) forces \(l\) and \(p_0\)
to have the same colour. The condition at \(l\) now forces
\(p_l\) to have this colour too. The single-vertex case is
immediate. Since \(C_0>1\), all primes have colour zero,
giving the asserted equation.
\end{proof}

\begin{lemma}\label{lem:y106}
Let \(A\) be squarefree with \(3\nmid A\). Assume that
\(A\) is even or \(S(A)\ne\varnothing\).
There exists a squarefree product \(R\) of new admissible
primes for which
\[
                       A s^2-R t^2=1
\]
has an integral solution. Exactly one prime of \(R\)
is three modulo four when \(S(A)\) is empty or has
odd size. Otherwise none are three modulo four. The primes can exceed any given bound
and can each be made squares at any prescribed finite set
of odd primes coprime to \(3A\).
\end{lemma}
\begin{proof}
Use the primes of \(A\), including two when present, as the
vertices of a tree. In the case of positive even
\(|S(A)|\), take a tree whose
vertices of odd degree are exactly \(S(A)\). To construct
one, start with a star on \(S(A)\) and subdivide an edge
with all remaining vertices. In every other case use
any tree, allowing one vertex.

For each edge \(e\) take a new admissible \(p_e\equiv1\bmod4\)
such that the primes of \(A\) which are nonsquares at \(p_e\)
are exactly the endpoints. Require the \(p_e\) to be pairwise
quadratic residues. If \(S(A)\) is empty or of odd size,
also choose a new
admissible \(r\equiv3\bmod4\), with all \(p_e\) squares
modulo \(r\), and require
\[
                    \left(\frac q r\right)=(-1)^{\deg(q)}
                             \qquad(q\mid A,\ q\text{ prime}).
\]
Let \(R\) be the product of the \(p_e\) and of \(r\) when
present. All these choices, including the additional square
requirements, follow by reciprocity and the prime search.
In particular the symbol of two at \(r\) can be chosen by
taking \(r\) to be three or seven modulo eight.

Put \(D=AR\), which is one modulo four if odd and two
modulo four otherwise. Apply \eqref{eq:cut106}.
At \(p_e\) the rule \eqref{eq:rule106} forces both endpoints
of \(e\) to have the same colour. Thus all old vertices
have one colour. When present, \(r\) has colour one.
Indeed the product of the old vertices of the opposite
colour is either \(1\) or \(A\), both squares modulo
\(r\) by the even sum of the degrees. The \(p_e\) are
squares there as well, so colour zero would contradict
\(\left(\frac{-1}r\right)=-1\).

If the old colour were one, then at each old odd vertex
the edges with \(p_e\) of colour zero would have even
degree. This holds at two as well by summing the degrees.
A nonempty subforest has a leaf. Hence no such edge exists
and \(C_0=1\), a contradiction.

The old colour is therefore zero. At each old odd vertex
\(q\), let \(m_q\) count the incident edges with \(p_e\)
of colour one. In the absence of \(r\) the required sign
is \(\left(\frac{-1}q\right)=(-1)^{\deg(q)}\) by the choice of the tree.
In the other case reciprocity gives
\[
              \left(\frac r q\right)
               =\left(\frac{-1}q\right)(-1)^{\deg(q)} .
\]
In both cases \eqref{eq:rule106} yields
\(m_q\equiv\deg(q)\bmod2\). Again the edges with \(p_e\)
of colour zero form an even-degree subforest, hence none
exist. Thus \(C_0=A\) and \(C_1=R\), as desired.
\end{proof}

\subsection{Two independent decision problems}

For sets \(I\subseteq J\) of nonnegative integers let
\((\lambda_i)_{i\ge0}\) be an increasing sequence of
primes seven modulo 24 and \(T\) a decidable set of
primes three modulo four outside this sequence, all one
modulo three. For any such data define
\begin{equation}\label{eq:sets106}
\begin{aligned}
 M&=T\cup\{\lambda_i:i\in I\},\\
 G&=\{q\text{ prime}:q\equiv3\bmod4,\ q\ne3,\ 
             q\notin\{\lambda_i:i\notin J\}\}.
\end{aligned}
\end{equation}
Thus \(M\subseteq G\). The sequence, the set \(T\) and
the field in the next theorem are produced from enumerations
of \(I,J\).

\begin{theorem}\label{th:positions106}
For any computably enumerable \(I\subseteq J\) there exist
data as in \eqref{eq:sets106} with computable \(\lambda_i\)
and a decidable totally real multiquadratic field \(L\) of
infinite degree with effective Northcott such that the
following hold for every \(a\ge1\) in both arities.
\begin{enumerate}
\item The \(X\) test for \(F_{a,j}=0\) succeeds exactly when
\(S(a)\subseteq M\). This equivalence persists for
\(X,Z\in L,\ Y\in\Q,\ W\in\Z\) with \(W\) omitted
in arity three.
\item The \(X\)-or-\(Y\) test succeeds exactly when
\(S(a)\subseteq G\). This is equivalent to solubility over
any ring \(\mathcal O_L\subseteq B\subseteq L\).
\item When \(v_2(a)\) is odd, (ii) still holds if only
\(Y\) may belong to \(\mathcal D_L\) and all the other
coordinates must be in \(\Z\).
\item All affirmative tests admit the stated witnesses with
\(Z=W=0\) and \(X^2-aY^2=a\). Thus both criteria also
hold for this binary equation. The quartics satisfy all
the geometric and local conclusions of Lemma~\ref{lem:shape106}.
\end{enumerate}
\end{theorem}

\begin{proof}
Our construction will allow precisely the primes of \(M\)
among the prime factors three modulo four of the radicands.
At the same time every prime three modulo four outside \(G\)
will split completely in every finite layer.

At stage \(n\) choose a new admissible label
\(\lambda_n\equiv7\bmod24\) larger than all earlier labels
and all primes used so far. Make every previous prime factor
of a radicand a square modulo \(\lambda_n\). This is possible
by prescribing \(\lambda_n\) to be \(1\) modulo the old
factors one modulo four and \(-1\) modulo those three modulo
four, and using reciprocity. Run the two enumerations for
\(n\) steps, recording entries in \(I\) also in \(J\).
Protect every label so far whose index has not yet appeared
in \(J\). In this stage every new radicand must be a
nonzero square modulo each protected label.

Maintain the finite list of primes of \(T\) chosen so far,
initially empty. Process the following requests once each as
soon as eligible. At stage \(n\) inspect positive squarefree
integers at most \(n+1\) in increasing order. Use only
primes below \(\lambda_n\) in these integers, so that
membership among the labels is settled. New auxiliary primes
always exceed \(2^n\), all current labels, the integer being
processed and all previously chosen primes.

\emph{First pass.} For a squarefree \(bc\), where
\(c=\prod_{q\in S(bc)}q\), suppose each prime of \(c\)
is already in \(T\) or is a label whose index has been
seen in \(I\). Apply Lemma~\ref{lem:x106} to \(b\).
At each protected label prescribe for \(P\) the symbol of
\(c\), which is nonzero by \(I\subseteq J\) and the
enumeration convention. Adjoin \(\sqrt{cP}\). If
\(a=k^2bc\), the solution \(u^2-bP v^2=-1\) gives
\begin{equation}\label{eq:x106}
       X=k b v\sqrt{cP},\qquad Y=u,\qquad
              X^2-aY^2=a .
\end{equation}

\emph{Second pass.} For squarefree \(A\) with
either \(A\) even or \(S(A)\ne\varnothing\), require also
\(3\nmid A\) and no protected
label dividing \(A\). Apply Lemma~\ref{lem:y106}, making
each new prime a square at all protected labels. Adjoin
\(\sqrt R\), and if the prime \(r\) occurs put it in
\(T\) for use starting at the next stage. For \(a=k^2 A\)
the solution \(A s^2-R t^2=1\) gives
\begin{equation}\label{eq:y106}
        X=k A s,\qquad Y=t\sqrt R,\qquad X^2-aY^2=a .
\end{equation}

A request which meets its eventual criterion is processed
at a finite stage. For the first pass only finitely many
enumeration entries or additions to \(T\) are needed. For
the second pass only finitely many releases from protection
are needed. The sequence of labels is computable and strictly
increasing. Membership in \(T\) is decidable since every
addition at stage \(n\) exceeds \(2^n\).

Let \(L\) be the union of the layers. Each new radicand
has its own new prime, \(p_0\) in the first pass and
any prime of \(R\) in the second. These chosen primes have
parity matrix the identity, since no prime added to \(T\)
is used in a first pass at the same stage.
Lemma~\ref{lem:inertia103c} gives decidability and effective
Northcott. The first pass alone acts infinitely often, for
instance on primes one modulo four, so the degree is infinite.
All radicands are positive and supported on admissible primes.
In particular every radicand is one modulo three.

If \(S(a)\subseteq M\), formula \eqref{eq:x106} applies.
If \(S(a)\subseteq G\), use \eqref{eq:y106} when \(S(a)\)
is nonempty or \(v_2(a)\) is odd, and \eqref{eq:x106} otherwise. These are
algebraic integers on the first level in \eqref{eq:levels106},
with at most one coordinate outside \(\Z\).

Conversely let \(q\in S(a)\). In the enlarged first domain,
\eqref{eq:levels106} implies \(X^2\in\Q\). Write
\(e=v_q(a)\). Since \(-1\) is a nonsquare and
\(u\equiv1\bmod q\), with \(v_q(0)=+\infty\) we obtain
\[
 v_q\big(a(Y^2+u)\big)=e+2\min(0,v_q(Y))<2e
                            \le v_q(j a^2 W^2).
\]
Here and below the omitted term is zero. Thus \(X^2\)
has odd \(q\)-order. Outside \(M\) no prime three modulo
four divides any radicand, so every layer is unramified
at such a prime. A square in an unramified extension
cannot have odd order. This proves necessity in (i).

If \(q\notin G\), then \(q=3\) or \(q\) is a label
protected forever. In either case every finite layer embeds
into \(\Q_q\). A proposed \(L\)-point lies in one such
layer. In \eqref{eq:levels106} the right side still has
odd order in \(\Q_q\), whereas the left side, a sum of
two squares or a single square, has even order whenever
nonzero. This is impossible. Necessity follows over the
whole field. The same argument with \(u=1\) and \(W=0\)
works directly for the binary equation. This proves all
claims.
\end{proof}

\begin{example}\label{ex:contrast106}
The prime \(23\) is two modulo three. It belongs to
\(G\setminus M\) in every construction above. For \(A=23\)
we may illustrate the second pass with \(r=367\).
The tree has a single vertex and no edges. The prime
\(367\) is admissible and \(23\cdot4^2-367=1\), giving
\[
                   92^2-23(\sqrt{367})^2=23.
\]
In a layer containing this square root the point uses
\(Y\), and an \(X\)-only point is impossible since its
square would have odd order at \(23\). The stage rules
may select a different \(r\), with the same distinction.

For a first-pass calculation take \(a=14\), \(c=7\),
\(b=2\), \(P=949=13\cdot73\).
The two new primes are admissible, and the negative Pell
identity \(2309^2-1898\cdot53^2=-1\) gives
\[
          (106\sqrt{6643})^2-14\cdot2309^2=14 .
\]
These examples illustrate the local choices independently
of the size bounds and of which labels the enumeration
releases.
\end{example}

\begin{corollary}\label{cor:degrees106}
The two full parameter sets in Theorem~\ref{th:positions106}
have respectively the truth-table degrees of \(I\) and \(J\).
Every ordered pair of computably enumerable truth-table degrees
can occur. Taking \(I=J\) to be the halting set gives a single
many-one reduction for both arities, both tests and every
intermediate ring. For this choice the full parameter sets
are many-one complete, even for intermediate rings with no
assumption on their presentation.
\end{corollary}
\begin{proof}
At \(a=\lambda_i\) the answers are membership of \(i\) in
\(I\) and \(J\), respectively. In the other direction factor
\(a\), form \(S(a)\), and test membership in the label list
and in \(T\) as needed. The remaining queries form a finite
conjunction determined before any oracle answer is given.
In particular both sets are computably enumerable by the
criteria themselves. For arbitrary computably enumerable
\(C,D\), take
\[
 I=\{2n:n\in C\},\qquad
 J=\{2n:n\ge0\}\cup\{2n+1:n\in D\}.
\]
Then \(I\subseteq J\) and their respective degrees are those
of \(C,D\). The last assertion follows by the label reduction.
\end{proof}

\begin{corollary}\label{cor:swap106}
For the family \(a=4n+2\), \(n\ge0\), the two prescribed
truth-table degrees are realised by moving the sole permitted
quadratic integer from \(X\) to \(Y\), keeping the polynomial
and the field fixed. The \(Y\) test agrees with every
intermediate ring on every input.
\end{corollary}
\begin{proof}
Here \(v_2(a)=1\). At \(n=(\lambda_i-1)/2\) one has
\(S(4n+2)=\{\lambda_i\}\). The two reductions and upper
bounds of Corollary~\ref{cor:degrees106} apply unchanged.
\end{proof}

\begin{remark}\label{rem:odd106}
The parity assumption in the last argument matters. For
odd \(A\) with \(S(A)=\varnothing\), adding \(r\) gives
\(D\equiv3\bmod4\). Even adding a prime \(w\equiv5\bmod8\)
which is a nonsquare at \(r\) and a square at all old
vertices need not force an even second coordinate. Take
\[
             A=41,\quad r=271,\quad w=1117.
\]
Here \(41\) is a square at both new primes, whereas \(w\)
is a nonsquare at \(r\). Direct calculation gives
\(45798^2-41\cdot271\cdot1117\cdot13^2=1\).
Indeed \(45798\) is the least positive first coordinate
greater than one, as one verifies for second coordinates
\(1,\ldots,12\). The two factors now differ by two.
The factor not divisible by \(w\) can contain \(r\), so
the nonsquareness of \(2\) and \(-2\) at \(w\) gives no
contradiction. In fact, writing \(D=41rw\), a solution
\(41s^2-rw t^2=1\) would give a norm-one unit
\((2\cdot41s^2-1)+2st\sqrt D\) in \(\Z[\sqrt D]\).
Take \(s,t>0\). This unit is a power of the least positive
Pell unit. Modulo two the latter reduces to \(\sqrt D\)
of order two, so the exponent is even. Squaring a norm-one
unit of first coordinate \(m\) gives first coordinate
\(2m^2-1\), forcing \(41s^2=m^2\), impossible.
This rules out the specified choice of auxiliary primes.
\end{remark}

\begin{remark}\label{rem:ordinary106}
At every label even a rational point is impossible by the
valuation argument over \(\Q_{\lambda_i}\) after projection
to \(\mathcal E(\Q)\). More generally the ordinary integer
problem for this entire family is decidable. The two levels
in \eqref{eq:levels106} are quadratic equations, so apply
Grunewald and Segal~\cite{GS68} to each. The distinction
between one varying quadratic coordinate and none is
therefore essential to this construction.
\end{remark}
\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}